\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable,microtype,xcolor}
\usepackage[margin=1.05in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}
\newcommand{\C}{\mathcal C}
\newcommand{\Pp}{\mathcal P}
\newcommand{\F}{\mathcal F}
\newcommand{\V}{\mathcal V}
\newcommand{\Hh}{\mathfrak H}
\newcommand{\ind}{\mathbf 1}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\orb}{\operatorname{Orb}}

\newcommand{\lp}{\log^+}
\definecolor{inkteal}{RGB}{14,103,105}
\definecolor{inkblue}{RGB}{45,78,123}
\tikzset{panel/.style={draw=inkteal!75,rounded corners=2pt,fill=inkteal!4,align=center,inner sep=6pt,font=\small},arr/.style={-{Latex[length=2mm]},semithick,draw=inkblue}}
\title[Positive subclasses and structural certification]{Beyond the Halo Conjecture: Positive Subclass Certification}
\author{Fengyou Sun}
\date{December 16, 2026}
\subjclass[2020]{Primary 42B25; Secondary 28A15, 42B35, 46E30}
\keywords{Halo Conjecture, differentiation bases, native endpoint, dimensional lifting, geometric rigidity, inner approximation, rare bases}
\begin{document}
\begin{abstract}
We develop sufficient conditions for native differentiation by homothecy-invariant Busemann--Feller density bases. An asymmetric certification principle separates the full functional upper estimate from a lower indicator-testing skeleton. Independent products of arbitrary weak type $(1,1)$ bases have sharp logarithmic halos; more generally, coherent logarithmic profiles yield an additive endpoint rank law. Subcritical transverse products preserve superlinear doubling gauges, and projection-surjective couplings and synchronized block augmentations allow dimension to increase without the corresponding increase in endpoint complexity. Anchored inner approximation, null modifications and uniform affine filling preserve positive certification for nonconvex and topologically irregular prototypes. A quantitative mass-core rigidity principle reduces finite-convex-union bases to ellipsoidal bases and proves a linear versus $L\log L$ dichotomy for planar density bases with substantial rectangular cores in finitely many fixed frames. Sparse ordinal rank slices suffice for native lower bounds, and a block construction produces continuum many pairwise almost-disjoint positive bases with uniform sharp logarithmic halos. Uniform increasing and decreasing reconstruction theorems identify the analytic constants that must survive adaptive refinement. These results are independent of any proposed disproof of the unrestricted Halo Conjecture; they do not settle the general convex problem.
\end{abstract}
\maketitle

\section{Introduction}
The Halo Conjecture of de Guzm\'an \cite{deguzman} asks whether a homothecy-invariant density basis differentiates every function integrable with respect to its own indicator halo. Its central difficulty is that an indicator estimate is restricted, whereas differentiation at the associated native endpoint requires control of arbitrary functions. The classical Hardy--Littlewood and strong maximal theorems give positive examples. Rare rectangular bases provide many more sharp estimates; see \cite{hos} and the survey \cite{hagelstein}. We seek a geometric mechanism for extending positive endpoint results without silently replacing the native gauge by a larger one.

The companion article \cite{companion} develops finite-configuration criteria, uniform filling, coherent scale selection and dimensional transfer. A second companion manuscript \cite{counterexamples} studies reconstruction and proliferation of negative endpoint obstructions. Here we develop the positive counterpart: lower halo richness and full upper control are maintained separately, and then recombined. We do not use the announced counterexamples of \cite{goel}; their independent verification is immaterial to the theorems below.

The new directions are (i) a product calculus for coherent endpoints, including coupled and synchronized lifts; (ii) a reduction from nonconvex mass-core geometries to simpler model families; (iii) a rank-slice criterion that does not require an entire ordinal grid; and (iv) uniform positive proliferation by arbitrarily sparse selections of finite orbit blocks. We also supply the analytic transfer and limit arguments needed to use these results as a coherent certification framework. Several ingredients, especially maximal comparison, rare-basis lower estimates, and classical weak-type iteration, are known or follow from established methods. Our aim is the stated structural extensions and their combination, not a claim of priority for every ingredient.

\section{Native certification and its transfer}\label{sec:native}
A basis $\B$ is a nonempty collection of bounded nonempty open subsets of $\R^n$, closed under translations and positive dilations. Every point of a region is allowed to use that region (Busemann--Feller incidence). Write
\[
 M_\B f(x)=\sup_{x\in R\in\B}\frac{1}{|R|}\int_R|f|,\qquad
 C_\B(\alpha)=\sup_{0<|E|<\infty}\frac{|\{M_\B\ind_E>\alpha\}|}{|E|}.
\]
Here $0<\alpha<1$; $M_{\B,\delta}$ restricts the supremum to $\diam R<\delta$. A nonempty basis of this form is a density basis exactly when all its Tauberian constants are finite, by the classical BF criterion \cite{deguzman,bh}. Define
\[
 \Phi_\B(t)=\begin{cases}t,&0\le t\le1,\\ C_\B(1/t),&t>1.\end{cases}
\]
The positive class $\Hh_n$ consists of such density bases differentiating every measurable $f$ with $\int\Phi_\B(|f|)<\infty$, in the sense of all shrinking regions containing the observation point. We call this \emph{native certification}. All functions in the native class belong to $L^1$: for $t>1$, choose a measurable subset of one region of relative measure slightly larger than $1/t$ to see $\Phi_\B(t)\ge t$. The gauge is increasing and finite, with possible discontinuity at one; it is continuous on $(1,\infty)$ by \cite{bh}. A gauge $\Psi$ is doubling if $\Psi(2t)\le D\Psi(t)$ for all $t>0$. We write $X\lesssim Y$ when the constant is independent of the configurations or refinement stages being considered.

\begin{lemma}[Countable reduction]\label{lem:count}
Every basis as above has a countably generated complete-orbit subfamily giving the same maximal operators and the same suprema and infima of signed averages, including every strict diameter truncation.
\end{lemma}
\begin{proof}
For each integer $N$, rational ball $Q$, and rational $d>0$, take a countable dense set of indicators of regions in $(-N,N)^n$ containing $Q$ and having diameter less than $d$, in the $L^1$ metric. Choose actual regions representing the indicators and include their complete orbits. For any fixed region $R$ containing $x$ and any strict cutoff exceeding $\diam R$, choose $N,Q,d$ with $x\in Q\subset R$ and $d$ between $\diam R$ and the cutoff. The selected regions approximate $R$ in measure while retaining $x$ and the cutoff. Absolute continuity of integration gives convergence of averages on locally integrable functions. For each selected prototype, rational translations and positive rational dilations also suffice for computing the suprema, by continuity of translations and dilations in measure and openness at $x$. In particular, the fiberwise maximal functions below are jointly measurable, using this countable realization and Fubini.
\end{proof}

For clarity we record the precise native endpoint principle needed in the sequel. No convexity of the halo function is assumed.
\begin{lemma}[Native endpoint criterion]\label{lem:endpoint}
A homothecy-invariant BF density basis belongs to $\Hh_n$ if and only if its native gauge is doubling and there is $K<\infty$ such that
\begin{equation}\label{eq:weaknative}
 |\{M_\B f>\lambda\}|\le K\int_{\R^n}\Phi_\B(|f|/\lambda),\qquad \lambda>0.
\end{equation}
\end{lemma}
\begin{proof}
For sufficiency, doubling makes the modular stable under every fixed amplitude rescaling. Truncation in support and magnitude approximates a native-integrable function in the modular at any fixed rescaling. A bounded compactly supported function can in turn be approximated in $L^1$ by continuous compactly supported functions with a common amplitude bound. On bounded amplitude intervals $\Phi_\B(u)\le C_Tu$ for $0\le u\le T$, so the errors converge in the rescaled modular. Continuous functions are differentiated by shrinking regions. The oscillation estimate using $M_\B(f-g)+|f-g|$ for continuous $g$, followed by \eqref{eq:weaknative}, proves the assertion.

For necessity, we recall the small-cost flooding argument of \cite{companion}, giving its details here. Suppose for some fixed $\lambda>0$ the ratios $|\{M_\B h>\lambda\}|/\int\Phi_\B(h)$ are unbounded for bounded, compactly supported nonnegative $h$. From a witness extract a finite union of activating regions with arbitrarily small cost-to-union ratio. Restrict $h$ to the union and scale and translate the configuration into the unit cube. Periodize it, with union volume $u>0$ and cost $c$ in one period. For any $0<\zeta<1$, take $N=\lceil u^{-1}\log(2/\zeta)\rceil$ independent uniform translates on the torus. The expected uncovered fraction is at most $(1-u)^N\le\zeta/2$. Some choice therefore covers more than $1-\zeta$. The pointwise maximum of the translated witnesses costs at most $Nc\le(1+\log(2/\zeta))c/u$ per unit volume. Rescale the period to $1/L$ and restrict to $D=(-1,2)^n$. For large integral $L$, all activating copies meeting $Q_0=(0,1)^n$ are contained in $D$ and have diameter below any prescribed $\delta>0$. The cost on $D$ is at most $3^nNc$. Thus arbitrarily small cost gives activation above $\lambda$ on all but $\zeta$ of $Q_0$ at arbitrary small scales.

Take such witnesses $h_j$ at cutoffs $2^{-j}$ with exceptional measures less than $2^{-j}$ and costs summing to less than $\lambda/4$. The function $h=\sup_j h_j$ has cost at most the sum: pointwise the bound is immediate if the supremum is attained, and otherwise infinitely many terms are bounded below by a positive constant whenever the supremum is positive. Borel--Cantelli gives $\lim_{\delta\downarrow0}M_{\B,\delta}h\ge\lambda$ almost everywhere on $Q_0$, while $|\{h\ge\lambda/2\}|<1/2$. Native differentiation fails. Consequently native certification implies a finite ratio bound at every fixed threshold for bounded compactly supported tests. If doubling fails, there are $t$ tending to infinity for which $\Phi_\B(2t)/\Phi_\B(t)$ is unbounded. Testing with $t\ind_E$ at threshold $1/2$, and approximating the testing sets by bounded sets, contradicts the ratio bound just proved. This yields doubling. The finite ratio bound at threshold one extends by monotone truncation to arbitrary nonnegative inputs and then by homogeneity to \eqref{eq:weaknative}.
\end{proof}

\begin{theorem}[Asymmetric certification]\label{thm:asym}
Let $\Psi$ be a finite increasing doubling gauge with $\Psi(t)=t$ for $t\le1$ and $\Psi(t)\ge t$ above one. Suppose
\begin{equation}\label{eq:upper}
 |\{M_\A f>\lambda\}|\le K\int\Psi(|f|/\lambda),\qquad
 \Phi_\A(t)\ge c\Psi(t)\quad(t\ge t_0>1).
\end{equation}
Then $\A\in\Hh_n$ and $\Phi_\A\asymp\Psi$. In particular, if $\B_-\subset\A\subset\B_+$, it suffices that $\B_+$ supplies the upper estimate and $\B_-$ supplies the lower halo bound.
\end{theorem}
\begin{proof}
Indicator testing gives the upper native estimate. On $[1,t_0]$, monotonicity, finiteness and $\Phi_\A(t)\ge t$ provide the missing comparison; below one the gauges coincide. Thus $\Phi_\A$ is doubling, and \eqref{eq:upper} implies \eqref{eq:weaknative}. Apply Lemma~\ref{lem:endpoint}.
\end{proof}

\begin{corollary}[Maximal equivalence]\label{cor:equiv}
If $cM_\B\le M_\A\le CM_\B$ pointwise on nonnegative locally integrable inputs, then $\B\in\Hh_n$ if and only if $\A\in\Hh_n$. When either is certified their native halos are comparable. In particular, density admissibility of one implies that of the other.
\end{corollary}
\begin{proof}
For density admissibility, the upper bound gives $C_\A(\alpha)\le C_\B(\alpha/C)$ after increasing $C$ to at least one. If $\B$ is certified, its doubling and full native estimate follow from Lemma~\ref{lem:endpoint}. The two maximal comparisons give two-sided halo bounds with fixed changes of threshold; doubling absorbs them above a fixed argument, and monotonicity handles the bounded range. Transfer the functional inequality and apply Theorem~\ref{thm:asym}. Interchange the bases for the converse.
\end{proof}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=7mm]
\node[panel,text width=5.3cm] (u) {Upper geometric envelope\\ full weak modular bound with $\Psi$};
\node[panel,text width=5.3cm,below=of u] (a) {Intermediate basis $\A$\\ $\Phi_\A\asymp\Psi$};
\node[panel,text width=5.3cm,below=of a] (l) {Lower testing skeleton\\ $\Phi_-(t)\gtrsim\Psi(t)$};
\draw[arr] (u)--(a);\draw[arr] (l)--(a);
\end{tikzpicture}
\caption{The two independent obligations in native certification. The upper estimate alone does not identify the native endpoint.}\label{fig:sandwich}
\end{figure}

\section{Dimensional lifting and logarithmic rank}\label{sec:products}
Put $\psi_a(t)=t(1+\lp t)^a$, $a\ge0$. Independent products are full Cartesian products of regions, allowing separate homotheties in all factors. Write $T_i$ for the fiberwise maximal operator in coordinate group $i$. For nonnegative inputs the product maximal operator is at most $T_1\cdots T_m$, by Fubini and successive suprema. For product indicators, it equals the product of the individual maximal functions. We first give a general iteration estimate.
\begin{lemma}[Logarithmic composition]\label{lem:composition}
Suppose $T,S$ are positive sublinear, $L^\infty$-contractive maximal operators that preserve monotone limits of nonnegative inputs, each satisfying a full weak modular estimate with gauges $\psi_a$ and $\psi_b$, respectively. Then $TS$ satisfies a full weak modular estimate with gauge $\psi_{a+b+1}$.
\end{lemma}
\begin{proof}
By homogeneity take threshold one, and first use bounded compactly supported inputs; all relevant distribution estimates extend by monotone approximation for the geometric operators in use. Set $h=Sf$. The part $h\ind_{\{h\le1/2\}}$ contributes at most $1/2$. Thus the upper estimate for $T$ is bounded by a constant times $\int\psi_a(2h)\ind_{\{h>1/2\}}$. Layer cake bounds this by
\[
 C_a\left(|\{h>1/2\}|+\int_{1/2}^\infty (1+\lp u)^a|\{h>u\}|\,du\right).
\]
Similarly, truncate $f$ below $u/2$ before applying the estimate for $S$:
\[
 |\{h>u\}|\lesssim\int_{\{f>u/2\}}\psi_b(2f/u).
\]
Use Tonelli. For $t=f(x)>1/4$, the resulting integral is bounded by
\[
 Ct\int_{1/2}^{2t}(1+\lp u)^a(1+\lp(2t/u))^b\frac{du}{u}
 \lesssim t(1+\lp t)^{a+b+1}.
\]
The boundary term has the same bound, and for $t\le1/4$ there is no contribution. This proves the estimate. The fiberwise versions follow by Fubini; monotone approximation removes boundedness and support assumptions.
\end{proof}

\begin{definition}\label{def:coherent}
A basis with upper modular gauge $\psi_a$ has a coherent logarithmic lower profile of order $a$ if there exist constants $A>1,c>0$ such that for every integer $L\ge1$ a measurable $E_L$ of finite positive measure satisfies
\begin{equation}\label{eq:profile}
 |\{M_\B\ind_{E_L}>A^{-j}\}|\ge c|E_L|A^j(1+j)^a\quad(1\le j\le L).
\end{equation}
\end{definition}
The testing set may depend on $L$, but it must work at all the indicated thresholds. Changing the base $A$ changes constants only: round logarithmic thresholds and use monotonicity, ignoring finitely many small indices if needed.
\begin{theorem}[Coherent logarithmic products]\label{thm:logproduct}
If $\B_i$ ($1\le i\le m$) satisfies the full weak $\psi_{a_i}$ estimate and has a coherent lower profile of order $a_i$, then $\Pp=\bigotimes_i\B_i$ belongs to $\Hh_{\sum_i d_i}$ and
\begin{equation}\label{eq:rankadd}
 \Phi_\Pp(t)\asymp \psi_{a_1+\cdots+a_m+m-1}(t).
\end{equation}
The product has a coherent lower profile of the displayed order. In particular, the conclusion holds for arbitrary nonempty weak type $(1,1)$ BF factors, with all $a_i=0$.
\end{theorem}
\begin{proof}
The upper estimate follows from Lemma~\ref{lem:composition} (the classical case is related to \cite{jmz}). For the lower estimate, first choose a common base $B>1$ for the finitely many profiles by rounding logarithmic thresholds. At thresholds $B^{-l}$ the lower and upper bounds have the common scale $B^l(1+l)^{a_i}$ with fixed constants. Replace $B$ by $A=B^h$ for a sufficiently large integer $h$. The lower measure at threshold $A^{-j}$ is at least $c_i A^j(1+hj)^{a_i}|E_{i,hL}|$, whereas the upper measure at $A^{-(j-1)}$ is at most $C_i A^{j-1}(1+h(j-1))^{a_i}|E_{i,hL}|$. Since $a_i\ge0$, the ratio is at least $(c_i/C_i)B^h$, which we choose greater than two for every $i$. Relabel the corresponding test set as $E_{i,L}$. The disjoint bands
\[
 H_{i,j}=\{M_i\ind_{E_{i,L}}>A^{-j}\}\setminus
 \{M_i\ind_{E_{i,L}}>A^{-(j-1)}\}
\]
then have measure $\gtrsim |E_{i,L}|A^j(1+j)^{a_i}$ for $2\le j\le L$. For product testing sets $E=\prod_i E_{i,L}$, the product bands with $\sum_i j_i=k$ are disjoint and lie in the product halo at $A^{-k}$. Summing their measures gives a ratio at least
\[
 c A^k\sum_{\substack{\sum j_i=k\\j_i\ge2}}\prod_i(1+j_i)^{a_i}
 \gtrsim A^k(1+k)^{\sum_i a_i+m-1}
\]
for all sufficiently large $k\le L$. Indeed, for the lower bound restrict to compositions in which every $j_i$ is comparable to $k/m$; there are $\gtrsim k^{m-1}$ such compositions. Smaller indices are handled using $\Phi(t)\ge t$ or, for the same product testing set, density differentiation on $E$. The same set works throughout the range of thresholds. Theorem~\ref{thm:asym} proves certification.

Finally, any nonempty complete-orbit basis admits a coherent lower profile of order zero. Choose a prototype $R$ with $B(0,r)\subset R\subset B(0,R_0)$ and $E=B(0,r/2)$. For $s\ge1$, the region $sR$ contains $E$ and has average $|E|/(s^d|R|)$. Choose $s^d$ proportional to $A^j$ with proportionality constant small enough to activate at $A^{-j}$. For all sufficiently large $j$, the halo then has measure $\gtrsim A^j|E|$. Smaller indices follow from $M\ind_E=1$ on $E$. This proves the last assertion.
\end{proof}

For these classes define the \emph{effective logarithmic rank} to be $r=a+1$ when the halo is comparable to $\psi_a$. The rank of an independent coherent product is the sum of the factor ranks. In particular, $m$ independent weak $(1,1)$ factors give rank $m$, irrespective of their dimensions, and the product is not weak $(1,1)$ if $m\ge2$. The rank is a description of endpoint growth, not a universal dimension invariant.

\subsection{Subcritical transverse lifting}
\begin{theorem}[Subcritical auxiliary geometry]\label{thm:subcritical}
Let $\B\in\Hh_n$ have doubling native gauge $\Phi$ satisfying the lower power condition
\begin{equation}\label{eq:power}
 \Phi(vt)\ge c v^{p_0}\Phi(t)\quad(v,t\ge1),\qquad p_0>1.
\end{equation}
Let $\C$ on $\R^d$ satisfy $C_\C(\alpha)\le K\alpha^{-q}$ with $1\le q<p_0$. Then $\B\otimes\C$ is certified and its native gauge is comparable to $\Phi$. The auxiliary basis need not be native-certified.
\end{theorem}
\begin{proof}
The restricted estimate and $L^\infty$ contractivity imply strong $L^s$ boundedness of $M_\C$ for every $s>q$. Indeed, decompose $f\ind_{\{f>u/2\}}$ into dyadic bands above $u/2$, apply restricted weak type with a geometrically decreasing allocation of thresholds, and obtain weak type $(v,v)$ for any $v>q$; interpolation with $L^\infty$ gives strong $(s,s)$ for $q<v<s$. Equivalently this is standard restricted weak-type interpolation. Choose $q<s<p_0$. The full strong estimate and truncation at $u/2$ yield
\[
 |\{M_\C f>u\}|\lesssim u^{-s}\int_{\{|f|>u/2\}}|f|^s.
\]
To bound the product maximal operator at threshold one, set $h=T_\C f$ and discard $h\le1/2$. Lemma~\ref{lem:endpoint} gives
\[
 |\{T_\B h>1\}|\lesssim\int_{\{h>1/2\}}\Phi(2h)
 \lesssim\sum_{j\ge-1}\Phi(2^{j+2})|\{h>2^j\}|.
\]
By the preceding distribution estimate and Tonelli the last quantity is at most a constant times
\[
 \int_{\{|f|>1/4\}} |f|^s
 \sum_{\substack{j\ge-1\\2^j<2|f|}}\Phi(2^{j+2})2^{-sj}.
\]
For $t=|f|\ge1$, doubling absorbs fixed factors and \eqref{eq:power} bounds the sum by $C\Phi(t)t^{-s}$, a geometric series with ratio $2^{-(p_0-s)}$ when read down from the largest scale. For $1/4<t<1$, all indices lie in a fixed finite range and the integrand is $\lesssim t=\Phi(t)$. This proves the full weak modular upper bound. Testing on $E\times Q$ for a transverse cube $Q$ gives $C_{\B\otimes\C}(\alpha)\ge C_\B(\alpha)$, since $M_\C\ind_Q=1$ in $Q$. Apply Theorem~\ref{thm:asym}.
\end{proof}
This is a conditional transfer at superlinear lower power type, not an existence theorem for certified seeds with such native growth. For example, a power-$p$ certified seed, if available, can be combined with a restricted power-$q$ counterexample for $q<p$; the product is certified at its stronger native endpoint.

\begin{lemma}[Projection lower bound]\label{lem:projection}
Suppose $\A$ is a translation-invariant family of product regions $R\times S$ in $\R^{n+d}$ whose first-coordinate projections comprise a basis $\B$. Every $S$ is bounded, open and nonempty. Then $C_\A(\alpha)\ge C_\B(\alpha)$ for every $0<\alpha<1$.
\end{lemma}
\begin{proof}
Fix a test $E$ and a finite union of activated base regions $R_i$. For each $R_i$ choose one partner $S_i$ with $R_i\times S_i\in\A$. Choose a large cube $Q_L$ in the transverse space. If $y$ is further from its boundary than $\max_i\diam S_i$, then for each $i$ a translate of $S_i$ contains $y$ and lies inside $Q_L$. Full translation invariance in the transverse coordinates makes these admissible partners. The product halo of $E\times Q_L$ contains the base union times the inner cube. Divide by $|E||Q_L|$ and send $L\to\infty$. Finite unions exhaust the open halo, so taking the supremum gives the result.
\end{proof}
\begin{corollary}[Coupled lifting]\label{cor:coupled}
Under Theorem~\ref{thm:subcritical}, any homothecy-invariant subfamily of $\B\otimes\C$ projecting surjectively onto $\B$ is native-certified with halo comparable to $\Phi_\B$.
\end{corollary}
\begin{proof}The full product provides the upper bound, and Lemma~\ref{lem:projection} supplies the lower bound. Apply Theorem~\ref{thm:asym}.\end{proof}

\begin{theorem}[Synchronized block augmentation]\label{thm:sync}
Let $\B$ be a certified family of $r$-block rectangles (products of axis-parallel cubes in $\R^{d_i}$) with $\Phi_\B\asymp\psi_{r-1}$. Attach $k_i\ge0$ additional coordinates to block $i$, using a cube of side length between $L^{-1}\ell_i$ and $L\ell_i$ where $\ell_i$ is the original block side length. Suppose every base region has at least one such augmentation, and the augmented product family is homothecy invariant. Then it is certified, with the same native gauge up to constants.
\end{theorem}
\begin{proof}
In each enlarged block, the combined region is contained in a cube with a uniform volume ratio depending only on $L,d_i,k_i$. Thus the full weak upper estimate is that of $r$ independent cube maximal operators, not $r+\sum k_i$ independent operators. The projection lower bound of Lemma~\ref{lem:projection} gives $\Phi_{\widetilde\B}\ge\Phi_\B$. Apply Theorem~\ref{thm:asym}.
\end{proof}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=5mm]
\node[panel,text width=3.2cm] (s) {Certified seed\\ rank $r$, dimension $n$};
\node[panel,text width=3.2cm,right=13mm of s,yshift=11mm] (p) {Independent factor\\ rank $r+1$};
\node[panel,text width=3.2cm,right=13mm of s,yshift=-11mm] (c) {Synchronized block\\ rank $r$};
\draw[arr] (s.east) -- (p.west); \draw[arr] (s.east) -- (c.west);
\node[font=\footnotesize,below=4mm of c] {Both increase ambient dimension.};
\end{tikzpicture}
\caption{Independent weak-type factors add a logarithm when the seed has a coherent logarithmic profile; synchronized block augmentation preserves rank.}
\end{figure}

\section{Sparse scale selection and explicit lower skeletons}\label{sec:ordinal}
We now describe a geometric method of producing coherent lower profiles. It extends the ordinal-complete construction of \cite{companion}; its relation to the crystal constructions for rare bases in \cite{hos} should be kept in mind.

Let $\R^n=\prod_{i=1}^m\R^{d_i}$, and let $\B$ consist of complete orbits of block rectangles with side lengths $\ell_i(R)$. Write $e_i(R)=\lfloor\log_2\ell_i(R)\rfloor$. For a finite increasing list of integers $b_{i,1}<\cdots<b_{i,L}$ in each block, define the ordinal label
\[
 j_i(R)=\#\{s:b_{i,s}<e_i(R)\}.
\]
A family is ordinal complete if, for every $L$, some choice of the lists realizes every label in $\{0,\ldots,L\}^m$. Here we use a weaker, single-slice condition.

\begin{theorem}[Sparse ordinal lower bound]\label{thm:sparse}
Fix an integer $k\ge1$. Suppose for some lists of $L\ge k$ positions there is a collection $\mathcal J_k$ of realized labels with $\sum_i j_i=k$. Then
\begin{equation}\label{eq:sparse}
 \Phi_\B(2^{k+n+1})\ge c_m 2^k|\mathcal J_k|.
\end{equation}
In particular, if for every sufficiently large $k$ the lists can be chosen with $|\mathcal J_k|\gtrsim (1+k)^{r-1}$, then $\Phi_\B(t)\gtrsim\psi_{r-1}(t)$ for large $t$. If a matching full weak $\psi_{r-1}$ estimate holds, $\B$ is certified. The exponent $1\le r\le m$ may be real.
\end{theorem}
\begin{proof}
Select one realizing scale vector for each label in the finite slice. Choose $H$ exceeding every selected position and every rounded scale exponent, and work in $Q=[0,2^H)^n$. Negative binary positions denote fractional digits; dyadic boundaries are null. In one scalar coordinate per block, require all its $L$ chosen binary digits to equal zero. Let $E$ be this test set; $|E|=2^{-mL}|Q|$.

For a realizing scale vector, tile $Q$ by dyadic block rectangles with side lengths $2^{e_i}$. Exactly $j_i$ selected digits vary within a tile in block $i$. Let $H_{\mathbf j}$ be the union of tiles on which every fixed selected digit equals zero. Thus
\[
 |H_{\mathbf j}|=2^k|E|,\qquad \frac{1}{|D|}\int_D\ind_E=2^{-k}
\]
on every included tile $D$. Every such tile is contained, apart from its boundary, in a translate of the available rectangle of volume at most $2^n|D|$. Consequently $H_{\mathbf j}$ lies a.e. in the halo at threshold $2^{-k-n-1}$.

For labels $\mathbf j,\mathbf l$ on the same slice, their fixed-digit conditions are nested within each coordinate group, and their union imposes $mL-\sum_i\min(j_i,l_i)$ zeros. Hence
\[
 |H_{\mathbf j}\cap H_{\mathbf l}|=|H_{\mathbf j}|2^{-\|\mathbf j-\mathbf l\|_1/2}.
\]
For fixed $\mathbf j$ the relative intersections sum to at most $\sum_{z\in\mathbb Z^m}2^{-\|z\|_1/2}<\infty$. Cauchy--Schwarz applied to the overlap multiplicity gives
\[
 \left|\bigcup_{\mathbf j\in\mathcal J_k}H_{\mathbf j}\right|
 \ge\frac{(\sum_{\mathbf j}|H_{\mathbf j}|)^2}{\sum_{\mathbf j,\mathbf l}|H_{\mathbf j}\cap H_{\mathbf l}|}
 \gtrsim_m |\mathcal J_k|2^k|E|.
\]
This proves \eqref{eq:sparse}. Monotonicity fills the gaps between dyadic thresholds. The final assertion follows from Theorem~\ref{thm:asym}.
\end{proof}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.65]
\foreach \i in {0,...,6}{\foreach \j in {0,...,6}{
\fill[inkblue!45] (\i/2,\j/2) circle (2.1pt);
\pgfmathtruncatemacro{\s}{\i+\j}
\ifnum\s=6 \fill[inkteal] (5+\i/2,\j/2) circle (2.6pt);\else\fill[gray!18] (5+\i/2,\j/2) circle (1.4pt);\fi}}
\draw[inkteal,thick] (0,3)--(3,0);\draw[inkteal,dashed] (5,3)--(8,0);
\node[font=\small] at (1.5,-.6) {Full ordinal grid};
\node[font=\small] at (6.5,-.6) {Single critical slice};
\end{tikzpicture}
\caption{A lower-bound certificate uses the realized labels on the critical slice. An independent upper estimate is still required for a positive endpoint.}
\end{figure}
\begin{corollary}[Full block rank and coherent profiles]\label{cor:ordinal}
An ordinal-complete $m$-block family is certified at $\psi_{m-1}$ and has a coherent lower profile of order $m-1$. In fact the same conclusion about certification follows from sparse richness of order $m$ without full ordinal completeness.
\end{corollary}
\begin{proof}
Use the full product of cube bases for the upper bound. In the ordinal-complete case, choose one test set as in the proof of Theorem~\ref{thm:sparse} with a fixed list of length $L$ and realizing vectors for all labels. The slice $k\le L$ has $\binom{k+m-1}{m-1}$ labels. The same $E$ works for every such $k$, proving coherence (absorb the fixed shift $n+1$ in thresholds by taking longer lists and adjusting constants for the finitely many small indices). In the sparse case apply Theorem~\ref{thm:sparse} at each $k$.
\end{proof}

\begin{corollary}[Two-block dichotomy]\label{cor:two}
For any nonempty family of full homothecy orbits of two-block rectangles, bounded side-length ratios in both directions give a linear halo and weak type $(1,1)$. Otherwise its native halo is comparable to $\psi_1$, it has a coherent lower profile, and it is certified.
\end{corollary}
\begin{proof}
Bounded ratios give uniform cube filling. Otherwise, exchange blocks if needed and select ratios $\rho_0,\ldots,\rho_L$ with integer logarithms $b_0<\cdots<b_L$ separated by more than $L+1$. The available rounded exponents include $(j,b_i+j)$ for $0\le i,j\le L$ by independent selection of a prototype and a common homothety. Use digit positions $0,\ldots,L-1$ in the first block and $b_0+L,\ldots,b_{L-1}+L$ in the second. The corresponding labels are $(j,i)$: in the second block the earlier positions lie strictly below $b_i+j$ and all later ones lie at or above it. Thus ordinal completeness holds, and Corollary~\ref{cor:ordinal} applies.
\end{proof}

As a result, products of $k$ independent factors, each a cube-like or two-block family with $u$ unbounded-ratio two-block factors, have sharp rank $k+u$ by Theorem~\ref{thm:logproduct}. The explicit two-block lower bound works even for arbitrarily sparse ratios. No analogous assertion for all general correlated multi-block families is made.

\section{Geometry on demand: uniform filling and mass-core rigidity}\label{sec:geometry}
\subsection{Uniform filling and affine deformation}
For a bounded open prototype $R$, denote its complete homothecy orbit by $\orb(R)$. The following comparison is central: it does not require the region to contain a convex subset of comparable volume.
\begin{theorem}[Affine filling comparison, from \cite{companion}]\label{thm:fill}
Suppose $R\subset P$, with $P$ a parallelepiped and $|R|\ge\eta|P|$ for $\eta>0$. Then
\[
 c_{n,\eta}M_{\orb(P)}f\le M_{\orb(R)}f\le\eta^{-1}M_{\orb(P)}f.
\]
The constants do not depend on eccentricity or the topology of $R$.
\end{theorem}
\begin{proof}
The upper bound is containment. Normalize $P=(0,1)^n$ by an affine transformation and put $h(v)=|R\cap(R-v)|/|R|$. For a unit vector $e$ and $0<s\le\sqrt n$, split each line parallel to $e$ into intervals of length $s$. If $l_{z,j}$ are the lengths occupied by $R$ on the intervals of the fiber $z\in e^\perp$, the pairs in a common interval give
\[
 \int_{-s}^s |R\cap(R-te)|\,dt\ge\int_{e^\perp}\sum_j l_{z,j}^2\,dz.
\]
The projection of the unit cube has uniformly bounded measure, and the number of intervals meeting each fiber of the cube is at most $C_n(1+s^{-1})$. Cauchy--Schwarz bounds the right-hand side below by $c_ns|R|^2$. By evenness, $\int_0^s h(te)\,dt\ge c_n\eta s$. Since $h\le1$, a sufficiently small $a=c_n'\eta\in(0,1)$ gives $\int_{as}^s h(te)\,dt\ge c_n''\eta s$. The substitution $t=s/u$ gives $\int_1^{1/a}h(se/u)\,du\ge c_n''\eta$.

For $x\in P$, average the permissible averages over $x+u(R-z)$, where $z$ is uniform in $R$ and $u$ uniform in $[1,1/a]$. Each region contains $x$. The resulting kernel at displacement $v$ is
\[
 \frac{1}{(1/a-1)|R|}\int_1^{1/a}u^{-n}h(v/u)\,du.
\]
It is bounded below by a positive constant depending on $n,\eta$ for $|v|\le\sqrt n$, also at $v=0$. The average therefore dominates $c_{n,\eta}\int_P f$. Undo the affine normalization and repeat for all homothetic copies of $P$ to obtain the lower bound.
\end{proof}
\begin{corollary}[Uniform nonconvex replacements]\label{cor:fill}
A certified parallelepiped family remains certified if every prototype $P$ is replaced by one or more arbitrary bounded open subsets $R\subset P$ with $|R|\ge\eta|P|$ uniformly, with at least one replacement for each $P$. The native gauge is preserved up to constants.
\end{corollary}
\begin{proof}Take orbit suprema in Theorem~\ref{thm:fill}, then use Corollary~\ref{cor:equiv}.\end{proof}
For $P=D(-1,1)^n$ with invertible $D$, one may replace $P$ by $T_PD U_P$, where $U_P\subset(-1,1)^n$ is uniformly filled and
\[
 \|D^{-1}T_PD\|_\infty,\quad\|(D^{-1}T_PD)^{-1}\|_\infty\le K.
\]
Indeed the replacement lies in $KP$ and has uniformly comparable volume, so Corollary~\ref{cor:fill} applies to the model $KP$ (which belongs to the same orbit as $P$). In the plane, for aspect ratio $\rho\ge1$, the condition $|\theta|\le K_0/\rho$ for a prototype-dependent rotation gives these normalized bounds. It allows infinitely many directions while preserving the appropriate aligned model halo. Arbitrary direction sets are not covered.

\subsection{Remote anchors and mass cores}
\begin{theorem}[Mass-core rigidity]\label{thm:core}
Let $\B$ be a BF density basis. Suppose every $R$ has a parallelepiped $P_R$ with
\begin{equation}\label{eq:core}
 |R\cap P_R|\ge\eta|R|,\qquad |P_R|\le A|R|,
\end{equation}
where $\eta>0,A<\infty$ are uniform. Then $R\subset LP_R$ for a constant $L$ depending only on $n,\eta,C_\B(\eta/2)$, with dilation about the center. The selected parallelepiped orbit family $\Pp=\bigcup_R\orb(P_R)$ is a density basis and satisfies $M_\Pp\asymp M_\B$. Thus $\B$ is certified if and only if $\Pp$ is certified. The comparison constants may also depend on $A$.
\end{theorem}
\begin{proof}
Normalize $P_R=(-1,1)^n$ by an affine change of variables; the Tauberian constants of the transformed entire basis are unchanged. For $1/2\le s\le1$ and $z\in(-1/2,1/2)^n$, the region $sR+z$ has average at least $\eta$ of the indicator of $E=(-2,2)^n$, since the image of $R\cap P_R$ is contained in $E$. For any $x\in R$, BF incidence implies that the halo at $\eta/2$ contains
\[
 \bigcup_{1/2\le s\le1}(sx+(-1/2,1/2)^n).
\]
Its volume is at least $c_n\|x\|_\infty$ (for example, take disjoint translates at equally spaced points along the longest coordinate). The Tauberian bound is at most $4^n C_\B(\eta/2)$, bounding $\|x\|_\infty$ uniformly. Undo normalization. Now $R\subset LP_R$ and $|LP_R|\le L^nA|R|$. Apply Theorem~\ref{thm:fill} to each pair, use $\orb(LP_R)=\orb(P_R)$, and take suprema. Corollary~\ref{cor:equiv} proves the remaining statements.
\end{proof}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.85]
\draw[dashed,gray] (-1.4,-1) rectangle (1.4,1);
\filldraw[fill=inkteal!22,draw=inkteal] (-.7,-.5) rectangle (.6,.5);
\node[font=\small] at (-.05,0) {core};
\draw[gray,dashed] (.7,.1) to[out=15,in=190] (5.8,.15);
\filldraw[fill=inkblue!9,draw=inkblue,dashed,rounded corners=9pt] (2.8,-.3) rectangle (6,.6);
\draw[inkblue,very thick] (3,.15)--(5.8,.15);
\fill[inkblue] (5.8,.15) circle (2.6pt);
\node[font=\small,above] at (5.8,.6) {anchor $x$};
\node[font=\small,below] at (4.4,-.3) {dilation halo};
\node[font=\small,below] at (0,-1) {test cube};
\end{tikzpicture}
\caption{A fixed substantial core activates an entire thickened segment of remote anchors as the dilation varies. Density admissibility bounds its length in normalized coordinates.}
\end{figure}

The same result holds with ellipsoidal cores: normalize the ellipsoid to a ball, or pass to a comparable parallelepiped. We stress that $\Pp$ in Theorem~\ref{thm:core} is the family of \emph{selected} cores, not an arbitrary larger model family. A general subfamily of a certified basis need not be certified by mere domination.

\begin{corollary}[Linear-halo subclasses]\label{cor:linear}
Every density basis satisfying \eqref{eq:core} with uniformly bounded Euclidean eccentricity of its cores is weak type $(1,1)$, with $\Phi(t)\asymp t$. In particular this holds for one-dimensional bases with a uniformly substantial interval component, for unions of at most $N$ intervals, and in any dimension for unions of at most $N$ balls or uniformly bounded-eccentricity ellipsoids. The conclusion also holds for arbitrary open regions uniformly filling enclosing cubes without assuming density admissibility in advance.
\end{corollary}
\begin{proof}
The selected cores are uniformly cube-filled and their maximal operator is dominated by a fixed multiple of the cube maximal operator. A union of at most $N$ pieces has one piece of measure at least $|R|/N$; take the largest piece or a comparable parallelepiped as the core. Direct cube domination proves the last assertion. The universal lower estimate $\Phi(t)\ge t$ and Theorem~\ref{thm:asym} finish the proof.
\end{proof}
\begin{corollary}[Reduction of finite convex unions]\label{cor:convex}
If every region of a BF density basis is a union of at most $N$ bounded open convex sets, or more generally contains a convex subset of measure at least $\eta|R|$, then the basis is maximal-equivalent to a homothecy-invariant ellipsoidal density basis. It is certified if and only if the resulting ellipsoidal basis is certified.
\end{corollary}
\begin{proof}
The largest convex component has a fixed mass fraction. John's ellipsoid theorem \cite{john} supplies an inscribed ellipsoid of a dimension-dependent fraction of that mass (use the interior of the convex body or a slight shrink). The remote-anchor argument for the ellipsoid yields $E_R\subset R\subset LE_R$, with $|E_R|\gtrsim|R|$. Direct containment in both directions at orbit level gives maximal equivalence. Apply Corollary~\ref{cor:equiv}.
\end{proof}
In particular the universal convex Halo problem is equivalent, in each fixed dimension, to the problem for density bases of uniformly finite convex unions: the implication from the convex case follows from this corollary and the converse is inclusion. This is a reduction, not a solution of the convex problem.

\begin{theorem}[Planar finite-frame core dichotomy]\label{thm:planar}
Suppose $\B$ is a planar BF density basis and its regions have mass cores satisfying \eqref{eq:core}, where each $P_R$ is a rectangle in one of finitely many fixed orthogonal coordinate frames (or a parallelogram in finitely many fixed affine frames). Then $\B$ is certified. If the core aspect ratios are uniformly bounded in both directions, its halo is linear; otherwise
\[
 \Phi_\B(t)\asymp t(1+\lp t).
\]
In the latter case the operator is not weak type $(1,1)$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:core} reduces to the selected core basis. Split it according to the finitely many fixed frames, discarding empty families. In each frame a fixed invertible affine map reduces the problem to axis-parallel rectangles; Lebesgue measure ratios and the full weak estimate are invariant under this conjugation. Corollary~\ref{cor:two} gives the dichotomy in each frame. The maximum of finitely many maximal operators has superlevel measure at most the sum of the component superlevel measures, and its halo is at least each component halo. Hence the upper and lower gauges match at the largest of the finitely many ranks. Transfer through Corollary~\ref{cor:equiv}.
\end{proof}
\begin{corollary}[Concrete nonconvex subclasses]\label{cor:nonconvex}
Theorem~\ref{thm:planar} applies to density bases of unions of at most $N$ rectangles in finitely many fixed frames. It also applies to arbitrary numbers of pieces if one such rectangle captures a uniformly positive fraction of the total mass, and to partial-overlap cores as in \eqref{eq:core}. The same reduction works in higher dimensions when all selected cores, in finitely many fixed affine frames, are one- or two-block rectangles.
\end{corollary}
\begin{proof}For the finite union take the largest constituent rectangle. For the higher-dimensional case, apply Corollary~\ref{cor:two} in the respective block coordinates, followed by the same finite-union argument.\end{proof}

For an explicit positive family beyond weak type $(1,1)$, take all homotheties of arbitrary open subsets of the rectangles $(0,2^{j^2})\times(0,1)$, $j\ge1$, having area at least a fixed fraction of their envelope. By Corollaries~\ref{cor:two} and \ref{cor:fill}, the full family has sharp $L\log L$ native endpoint, even though its members can have arbitrarily many components. One may take only a single such subset for each $j$. For example, take two copies of a fixed compact nowhere dense set of positive measure in the unit interval, form their product, take shrinking open neighborhoods in the square, and stretch them to the prescribed rectangles. In normalized coordinates the largest possible volume of a convex subset tends to zero: otherwise a Hausdorff convergent subsequence of the closures of convex subsets would give a positive-volume convex subset of the nowhere dense compact product. This distinguishes uniform affine filling from the mass-core hypothesis; neither is a claim that topological regularity alone determines the native endpoint.

\section{Anchored inner reconstruction and topology}\label{sec:inner}
Nested inner exhaustion can be obstructed by topology, as for an annulus exhausted by simply connected domains. For maximal averages it is sufficient to retain the anchor and approximate in measure. We include the reconstruction argument from \cite{counterexamples} in a form suited to positive certification.
\begin{lemma}[Anchored approximation]\label{lem:anchor}
For any bounded nonempty open set $U\subset\R^n$, there is a countable collection of finite unions of open balls with disjoint closures compactly contained in $U$, such that each $x\in U$ belongs to a sequence $V_j$ in the collection with
\[
 |U\setminus V_j|\to0,\qquad \diam V_j\to\diam U.
\]
If $U$ is connected and $n\ge2$, the collection may instead consist of domains with real-analytic boundary whose closures are diffeomorphic to closed balls.
\end{lemma}
\begin{proof}
For each rational anchor ball $Q\Subset U$, retain $Q$ and use the Vitali covering theorem in $U\setminus\overline Q$ to choose finitely many disjoint balls missing less than $1/j$ of that open set. Shrink slightly if needed for disjoint closures, with the error still tending to zero. The boundary of $Q$ is null. Every $x\in U$ is in some such anchor ball. Volume convergence implies diameter convergence since any two fixed small open neighborhoods of points of $U$ must eventually meet the approximants.

For connected $U$, connect the finite closed balls by a tree of thin tubes lying in $U$. Inductively, a path from the already joined collection to an unjoined ball can be trimmed between its last departure from the joined collection and its first meeting with another ball; smooth it to a simple arc with transverse endpoints. A sufficiently thin tube avoids all other pieces. After slightly enlarging the original balls and smoothing the attachments in collars, this produces a smooth closed ball (boundary connected sums of balls along distinct components are balls) contained in $U$ and containing the target balls in its interior. No cycles are introduced. Repeat finitely many times. Choose a smooth defining function with nonzero normal derivative near the compact boundary, negative inside and positive outside. On a containing box approximate it in $C^1$ by a real-analytic function, for example by Gaussian convolution of a smooth extension. The signs away from a small tubular neighborhood and the positive normal derivative within it persist. Its zero level is a regular analytic normal graph over the original boundary. The enclosed domain is diffeomorphic to the smooth ball and retains the required containment and target balls. Repeating over the rational anchors and error scales gives the claim.
\end{proof}
\begin{theorem}[Positive anchored reconstruction]\label{thm:inner}
For every $\B\in\Hh_n$ and $0<\eta<1$ there is a countably generated basis $\V_\eta$ whose prototypes are the approximants of Lemma~\ref{lem:anchor}, such that
\begin{align}
 M_\B f&\le M_{\V_\eta}f\le\eta^{-1}M_\B f,\label{eq:innermax}\\
 M_{\B,\delta}f&\le M_{\V_\eta,\delta}f\le\eta^{-1}M_{\B,\delta/\eta}f.\label{eq:innertrunc}
\end{align}
Consequently $\V_\eta$ is certified, with comparable native halo. If the original regions are connected and $n\ge2$, all reconstructed prototypes may have real-analytic ball boundaries in the original dimension.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:count} and choose a fixed anchored collection for each of the countably many prototypes $U$. Keep the approximants $V\Subset U$ with $|V|\ge\eta|U|$ and $\diam V\ge\eta\diam U$, including their complete orbits. The upper bounds follow from containment, volume and diameter comparison. At any $x\in U$ the anchor sequence eventually satisfies the constraints and its average converges to the average over $U$, by absolute continuity of integration. Its diameter is at most that of $U$, giving the lower bounds even with strict cutoffs. Corollary~\ref{cor:equiv} yields certification.
\end{proof}
\begin{corollary}[Monotone halo approximation]\label{cor:monotone}
For $0<\eta_1<\eta_2<\cdots\uparrow1$, using the same anchored collections gives decreasing families $\V_{\eta_j}$ with
\[
 M_{\V_{\eta_j}}f\downarrow M_\B f,\qquad
 \Phi_{\V_{\eta_j}}(t)\downarrow\Phi_\B(t)\quad(t>0).
\]
The doubling and full native modular constants can be chosen uniformly in $j$.
\end{corollary}
\begin{proof}
The maximal squeeze is \eqref{eq:innermax}. For $0<\alpha<1$,
\[
 C_\B(\alpha)\le C_{\V_{\eta_j}}(\alpha)\le C_\B(\eta_j\alpha).
\]
Continuity on the open threshold interval \cite{bh} proves convergence; for $t\le1$ the gauges agree by definition. A fixed threshold shift by $\eta_1$ is absorbed by doubling, so all the reconstructed gauges are uniformly comparable to $\Phi_\B$ on the whole half-line. The maximal upper bound transfers the full modular estimate with uniform constants. No continuity at $t=1$ is needed.
\end{proof}
The construction does not assert that the intersection of the decreasing families equals $\B$: it gives the exact limit of maximal operators and halos.

\begin{theorem}[Exact null-modification invariance]\label{thm:null}
Let $U,V$ be bounded nonempty open sets with $|U\triangle V|=0$. Then their complete-orbit maximal operators are identical, including all strict diameter truncations. Their upper and lower signed averaging extrema also agree.
\end{theorem}
\begin{proof}
Openness and equality a.e. imply $\overline U=\overline V$, hence equal diameters. If $x\in U$, choose $y_j\in V$ with $y_j\to x$. The translates $V+(x-y_j)$ contain $x$ and their indicators converge in $L^1$ to $\ind_U$. Thus the average of any locally integrable function over $U$ is a limit of averages over admissible translates, all of the same diameter. Repeat for every homothetic copy and interchange $U,V$. This proves equality of the extrema, for signed as well as nonnegative inputs.
\end{proof}
In particular, an open prototype may be replaced by its complement of a relatively closed null set, without changing its complete-orbit maximal operator or its native halo. Null Cantor perforations, slits, internal hypersurfaces and isolated punctures are examples. This conclusion needs no doubling hypothesis and holds for negative as well as positive endpoint behavior.

\begin{proposition}[Prescribed cavities and small positive-measure perforations]\label{prop:holes}
For a certified basis generated by connected analytic ball domains in dimension $n\ge2$, one may prescribe any finite number $N$ of interior ball cavities in the approximating prototypes while preserving native certification. One may also arrange unbounded cavity counts across the selected prototypes. More generally, compact nowhere dense perforations of positive measure tending to zero may be used in an anchored reconstruction.
\end{proposition}
\begin{proof}
For each rational anchor ball with compact closure inside $U$ and nonempty open complement in $U$, remove $N$ disjoint closed balls compactly inside the complement, with total volume tending to zero. Such anchors still cover $U$. The resulting domain is connected with analytic boundary and $N$ interior cavities; in dimension two its first Betti number is $N$. Its volume and diameter converge to those of $U$. The proof of Theorem~\ref{thm:inner} applies unchanged. Choosing $N=j$ at stage $j$ yields unbounded counts in the family (the topology distinguishes the stages). Replacing the removed balls by small compact positive-measure nowhere dense sets gives the other assertion, without claiming a smooth boundary or a prescribed connectivity in that case.
\end{proof}

\begin{corollary}[Unconditional positive analytic families of every integer rank]\label{cor:analyticrank}
For every $n\ge2$ and $1\le r\le n$, there exist homothecy-invariant BF density bases in $\R^n$ generated entirely by real-analytic ball domains, with native halo comparable to $\psi_{r-1}$. The same conclusion holds for prototypes with any fixed finite number of interior cavities, or with unbounded finite cavity counts. For $r\ge2$ these bases are not weak type $(1,1)$.
\end{corollary}
\begin{proof}
Choose a decomposition of $n$ into $r$ positive block dimensions and the full independent block cube basis. Theorem~\ref{thm:logproduct} supplies the exact logarithmic rank and positive endpoint; all its original prototypes are connected. Apply Theorem~\ref{thm:inner} and Proposition~\ref{prop:holes}. The maximal comparisons preserve the native gauge. If $r\ge2$, a linear weak estimate would contradict its logarithmically superlinear indicator growth.
\end{proof}
Thus even real-analytic topological balls can exhibit all the integer logarithmic ranks allowed by these block constructions. The conclusion is an existence statement for carefully reconstructed families, not a positive theorem for every analytic-ball basis.

\section{Adaptive limits and finite recombination}\label{sec:limits}
\begin{theorem}[Uniform increasing exhaustion]\label{thm:increasing}
Suppose $\B_j\subseteq\B_{j+1}$ are density bases with native gauges $\Phi_j$. Assume the full weak native inequalities hold with a common constant $K$, the gauges are doubling with a common constant $D$, and $\sup_j\Phi_j(t)<\infty$ for each $t>1$. Then $\B_\infty=\bigcup_j\B_j$ belongs to $\Hh_n$, and
\[
 M_{\B_j}f\uparrow M_{\B_\infty}f,\qquad \Phi_j(t)\uparrow\Phi_{\B_\infty}(t).
\]
\end{theorem}
\begin{proof}
The maximal convergence is immediate from the union. Strict superlevel sets increase; taking the supremum over indicators commutes with the supremum over $j$, proving halo convergence. Finiteness gives density admissibility. Pass to the limit in the full modular inequality using monotone convergence, and in the doubling inequality pointwise. Apply Lemma~\ref{lem:endpoint}.
\end{proof}
\begin{theorem}[Uniform decreasing reconstruction]\label{thm:decreasing}
Suppose $\V_j$ are certified bases containing a fixed nonempty basis $\B$, with $\Phi_{\V_j}(t)\downarrow\Phi_\B(t)$ pointwise, uniform full weak native constants and uniform doubling constants. Then $\B$ is certified.
\end{theorem}
\begin{proof}
For bounded compactly supported $f$, domination by each $M_{\V_j}$ gives a weak modular bound with $\Phi_{\V_j}$. The integrands are bounded by the first gauge at the fixed amplitude bound and vanish off the compact support. Dominated convergence gives the bound with $\Phi_\B$. Monotone truncation in amplitude and support extends it to general inputs. Uniform doubling passes to the limit and the halo is finite because $\B\subseteq\V_1$. Lemma~\ref{lem:endpoint} gives the result.
\end{proof}
The decreasing theorem does not require the geometric families themselves to be decreasing, only the stated upper domination and halo convergence. A decreasing intersection alone does not ensure that convergence. Corollary~\ref{cor:monotone} gives an explicit geometric example in which all the hypotheses hold.
\begin{theorem}[Finite recombination]\label{thm:union}
For finitely many certified bases $\B_1,\ldots,\B_N$ in the same dimension, their union $\B$ is certified, and
\[
 \max_i\Phi_{\B_i}(t)\le\Phi_\B(t)\le\sum_i\Phi_{\B_i}(t).
\]
If the component halos have logarithmic ranks $r_i$, the union has rank $\max_i r_i$.
\end{theorem}
\begin{proof}
The halo bounds follow from the union of the component superlevel sets. Any function with finite native modular for $\B$ belongs to each component native class, so outside a finite union of exceptional null sets each component differentiates it. Taking the maximum of finitely many shrinking oscillations proves differentiation by the union. The rank statement follows from the gauge comparisons.
\end{proof}

Thus on coherent logarithmic product classes the two operations have the algebraic rules $r_{\otimes}=\sum_i r_i$ and $r_{\cup}=\max_i r_i$, the second being valid for finite unions even without coherence. There is no assertion of stability under arbitrary countable unions. Every finite orbit family is weak type $(1,1)$ (each fixed bounded open prototype uniformly fills some enclosing cube), so an exhaustion by such families is possible for every countably generated basis. What distinguishes a certified limit is the uniformity in Theorem~\ref{thm:increasing}, not the stagewise positivity.

\section{Continuum proliferation of sharp positive bases}\label{sec:proliferation}
The counterexample proliferation theorem of \cite{counterexamples} requires a seed with native failure. There is an unconditional positive counterpart based on finite blocks that exhibit sharp lower estimates on increasingly long finite scale ranges.
\begin{theorem}[Uniform hereditary positive reconstruction]\label{thm:prolif}
Fix $r\ge2$ and a block decomposition $\R^n=\prod_{i=1}^r\R^{d_i}$ with $d_i\ge1$. There exist pairwise disjoint finite collections of prototype orbits $\F_j$, $j\ge1$, such that for every infinite $A\subset\mathbb N$, the union
\[
 \B_A=\bigcup_{j\in A}\F_j
\]
is native-certified and $\Phi_{\B_A}\asymp\psi_{r-1}$, with comparison and weak modular constants independent of $A$. The families also have coherent lower profiles with constants independent of $A$.
\end{theorem}
\begin{proof}
Choose integers $H_j$ so that $[H_j-j,H_j+j]$ are disjoint, for example $H_j=10j^2$. At stage $j$ take the orbits of block rectangles with exact dyadic side-length exponents
\[
 (e_1,\ldots,e_r)=(v_1,H_j+v_2,v_3,\ldots,v_r),\qquad 0\le v_i\le j,
\]
removing duplicates within a stage. Different stages are disjoint at the orbit level because $e_2-e_1$ is invariant under a common homothety for these prototypes and belongs to the respective disjoint interval.

The $j$ digit positions $0,\ldots,j-1$ in each block, shifted by $H_j$ in the second block, realize every label $(v_1,\ldots,v_r)\in\{0,\ldots,j\}^r$. The proof of Theorem~\ref{thm:sparse} therefore gives one set $E_j$ with the lower estimates
\[
 |\{M_{\F_j}\ind_{E_j}>2^{-k-n-1}\}|\gtrsim |E_j|2^k(1+k)^{r-1},\qquad 1\le k\le j,
\]
with constants independent of $j$ and $H_j$. Here $M_{\F_j}$ denotes the maximal operator of the union of its orbits. Every infinite $A$ contains arbitrarily large $j$, so these lower bounds hold on arbitrarily long ranges for the reconstructed basis. The shift of $n+1$ is absorbed as in Corollary~\ref{cor:ordinal}; all constants are uniform. The full $r$-block cube product gives a common functional upper bound, and Theorem~\ref{thm:asym} completes the proof.
\end{proof}
\begin{corollary}[Continuum many almost-disjoint positive bases]\label{cor:continuum}
For each $2\le r\le n$, there exist $2^{\aleph_0}$ distinct certified $r$-block bases of sharp rank $r$, with pairwise finite intersections of their prototype-orbit collections. Their endpoint constants can be chosen uniformly.
\end{corollary}
\begin{proof}
Enumerate the finite binary strings by natural numbers. Associate to every infinite binary sequence the infinite set of indices of its finite prefixes. Two distinct sequences share only finitely many prefixes. Apply Theorem~\ref{thm:prolif} to this almost-disjoint family of subsets. Disjointness and nonemptiness of the finite orbit blocks give distinct bases and finite orbit intersections.
\end{proof}
This is an orbit-level distinction, not a claim of pairwise maximal inequivalence or inequivalence under every affine transformation. The examples are positive beyond weak $(1,1)$; the distinction comes from arbitrary infinite selections of separated eccentricity blocks. Their uniform affine fillings and their synchronized block lifts are further certified families. Anchored analytic or perforated reconstructions are also certified, though pairwise almost-disjointness of the new prototypes is not asserted without a separate choice ensuring it.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.67cm]
\foreach \d in {0,...,4}{\pgfmathtruncatemacro{\N}{2^\d-1}\foreach \i in {0,...,\N}{\pgfmathsetmacro{\X}{8*(\i+.5)/2^\d}\coordinate (n\d-\i) at (\X,-\d);}}
\foreach \d in {1,...,4}{\pgfmathtruncatemacro{\N}{2^\d-1}\pgfmathtruncatemacro{\prev}{\d-1}\foreach \i in {0,...,\N}{\pgfmathtruncatemacro{\parn}{floor(\i/2)}\draw[gray!50] (n\prev-\parn)--(n\d-\i);}}
\foreach \d in {1,...,4}{\pgfmathtruncatemacro{\prev}{\d-1}\pgfmathtruncatemacro{\N}{2^\d-1}\pgfmathtruncatemacro{\P}{2^\prev-1}\draw[inkteal,thick] (n\prev-0)--(n\d-0);\draw[inkblue,thick] (n\prev-\P)--(n\d-\N);}
\foreach \d in {0,...,4}{\pgfmathtruncatemacro{\N}{2^\d-1}\foreach \i in {0,...,\N}{\fill[gray!55] (n\d-\i) circle (1.8pt);}\fill[inkteal] (n\d-0) circle (2.5pt);\fill[inkblue] (n\d-\N) circle (2.5pt);}
\node[font=\small,inkteal,below] at (1,-4.2) {Branch $A$};
\node[font=\small,inkblue,below] at (7,-4.2) {Branch $A'$};
\end{tikzpicture}
\caption{Each branch selects infinitely many finite orbit blocks. Shared initial blocks are finite; every infinite branch has the same sharp native endpoint.}
\end{figure}

\section{Catalogue and structural scope}\label{sec:catalogue}
For convenient reference, Table~\ref{tab:catalogue} groups the positive subclasses and closure mechanisms established or used above. Write $G_r=\psi_{r-1}$. A model-dependent entry includes the specified uniformity and the certification of its selected model as hypotheses. The table is not a count of independent new theorems.
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}p{.095\textwidth}p{.64\textwidth}p{.20\textwidth}@{}}
\caption{Certified families and reconstruction principles.}\label{tab:catalogue}\\
\toprule No. & Family or mechanism & Native gauge \\ \midrule\endfirsthead
\toprule No. & Family or mechanism & Native gauge \\ \midrule\endhead
\bottomrule\endfoot
PC-01 & Finite prototype-orbit families & $t$\\
PC-02 & Uniformly bounded-eccentricity, cube-filled families & $t$\\
PC-03 & Arbitrary open subsets uniformly filling enclosing cubes & $t$\\
PC-04 & Uniformly fat nonconvex regions in the volume-to-diameter sense & $t$\\
PC-05 & One-dimensional density bases with at most $N$ interval components & $t$\\
PC-06 & One-dimensional bases with uniformly substantial interval cores & $t$\\
PC-07 & Density bases of at most $N$ balls per region & $t$\\
PC-08 & Density bases with uniformly substantial ball cores & $t$\\
PC-09 & Density bases of at most $N$ bounded-eccentricity ellipsoids & $t$\\
PC-10 & Arbitrarily oriented, uniformly cube-filled shapes & $t$\\ \midrule
PC-11 & Independent products of $r$ weak $(1,1)$ factors & $G_r$\\
PC-12 & Products of uniformly filled nonconvex factors of linear halo & $G_r$\\
PC-13 & Products of cube-like and sparse two-block families & Sum of ranks\\
PC-14 & Products of coherent logarithmic endpoint factors & Sum of ranks\\
PC-15 & Ordinal-complete $r$-block families & $G_r$\\
PC-16 & Sparse rank slices with matching full upper estimate & $G_r$\\
PC-17 & Planar rectangular bases of unbounded eccentricity in one frame & $G_2$\\
PC-18 & Planar finite-rectangle unions, density admissible & $G_1$ or $G_2$\\
PC-19 & Planar finite-frame rectangular mass cores, density admissible & $G_1$ or $G_2$\\
PC-20 & Synchronized block augmentations of full-rank seeds & Seed $G_r$\\ \midrule
PC-21 & Uniformly filled nonconvex replacements of certified parallelepiped models & Preserved\\
PC-22 & Uniform anisotropic affine deformations of such models & Preserved\\
PC-23 & Controlled infinitely varying orientations & Preserved\\
PC-24 & Anchored smooth ball reconstructions of connected seeds & Preserved\\
PC-25 & Anchored analytic ball reconstructions of connected seeds & Preserved\\
PC-26 & Anchored finite disjoint ball-union reconstructions & Preserved\\
PC-27 & Anchored analytic reconstructions with prescribed finite cavities & Preserved\\
PC-28 & Anchored reconstructions with unbounded cavity count & Preserved\\
PC-29 & Open null Cantor-perforated modifications & Exact\\
PC-30 & Other open null fractal or slit modifications & Exact\\
PC-31 & Anchored positive-measure perforations with vanishing errors & Preserved\\
PC-32 & Intermediate bases with matching upper and lower gauges & Matching gauge\\ \midrule
PC-33 & Finite unions of certified bases & Maximum gauge\\
PC-34 & Uniform increasing certified exhaustions with finite limiting halo & Limit\\
PC-35 & Uniform decreasing reconstructions with halo convergence & Limit\\
PC-36 & Subcritical products at superlinear lower power type & Seed gauge\\
PC-37 & Projection-surjective coupled subcritical lifts & Seed gauge\\
PC-38 & Arbitrarily sparse infinite selections of sharp positive blocks & $G_r$\\
PC-39 & Continuum almost-disjoint positive orbit families & $G_r$\\
PC-40 & Higher-dimensional finite-frame one-/two-block mass cores & $G_1$ or $G_2$\\
PC-41 & Finite convex unions whose selected ellipsoidal model is certified & Model gauge\\
\end{longtable}
\endgroup

The linear-halo entries are classical or immediate geometric consequences, whereas the higher-rank entries use lower-testing richness as well as functional control. A topology-based entry is not a theorem for all regions with that topology: the same topology may be realized by noncertified families. For example, finite disjoint ball unions with no uniform component bound are certified here only when a uniform model comparison or another valid certificate is present.

\section{Adaptive structural certification: remaining questions}
The foregoing results suggest an adaptive procedure with two independent tasks. Construct an upper geometric envelope that yields a full modular bound with gauge $\Psi_j$; simultaneously extract a lower indicator-testing skeleton yielding $\Phi_j^-(t)\le\Phi_\B(t)$. A sufficient closing condition is a uniform upper estimate for the original basis (or for an exhaustion that covers it), together with
\[
 \Psi_j(t)\lesssim\Phi_j^-(t)\le\Phi_\B(t),\qquad t\ge1,
\]
and uniform doubling bounds. If the upper estimates only apply to approximating families, the hypotheses of Theorem~\ref{thm:increasing} or Theorem~\ref{thm:decreasing} must additionally be checked. The quotient of the upper gauge by the lower profile is a useful diagnostic, not a convergence theorem for an arbitrary adaptive algorithm.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=6mm]
\node[panel,text width=8cm] (s) {Unclassified BF density basis};
\node[panel,text width=3.55cm,below left=9mm and 2mm of s.south] (u) {Upper reconstruction\\ geometric envelope\\ full modular estimate};
\node[panel,text width=3.55cm,below right=9mm and 2mm of s.south] (l) {Lower reconstruction\\ sparse testing skeleton\\ native halo richness};
\node[panel,text width=8cm,below=32mm of s] (x) {Uniform endpoint comparison\\ $\Phi_j^-\le\Phi_\B$ and $\Psi_j\lesssim\Phi_j^-$};
\node[panel,text width=8cm,below=of x] (y) {Certification via a valid limit or direct maximal estimate};
\draw[arr] (s)--(u);\draw[arr] (s)--(l);\draw[arr] (u)--(x);\draw[arr] (l)--(x);\draw[arr] (x)--(y);
\end{tikzpicture}
\caption{Adaptive positive reconstruction. A uniform full endpoint bound and lower halo richness are the obligations, not automatic consequences of refinement.}
\end{figure}

Several questions remain beyond the present results.
\begin{enumerate}
\item Can general convex density bases be reduced to certified scale or directional models with uniform constants? The finite-convex-union reduction isolates but does not solve this problem.
\item For general correlated multiblock families, can sparse rank-slice information force a matching full functional estimate, rather than merely a lower bound? The results do not settle the Soria or general Zygmund conjectures.
\item Can coherence of lower profiles be deduced from general native logarithmic growth? The product law assumes coherence and does not assert it for all such halos.
\item Can independently constructed positive seeds with genuine superlinear power-type halos be found? Our subcritical product theorem preserves such a seed if available, but supplies no initial example.
\item Which infinite unions of individually certified geometric families admit uniform native bounds? Stagewise weak type $(1,1)$ alone is insufficient.
\end{enumerate}

The main conclusion is a distinction between ambient dimension, topology and effective endpoint complexity. Independent scales may add logarithmic rank, synchronized dimensions need not, and uniform geometric reconstruction can preserve rank under highly nonconvex modifications. The sharp positive classes and their hereditary proliferation are unconditional. The power-gauge transfer and the general convex-union reduction are conditional on their stipulated seed or model. No claim is made to resolve the unrestricted Halo Conjecture, to verify Goel's proposed disproof, or to establish novelty relative to every earlier result on rare bases. The native characterization, filling comparison and full ordinal-grid construction are explicitly credited to the companion work, with classical antecedents. The present extensions should be assessed against the complete literature before any priority claim.

\section*{Acknowledgments}
The author conceived the research and devised its mathematical framework. AI tools were used to assist with mathematical deductions and manuscript preparation.


\begin{thebibliography}{99}
\bibitem{bh} O. V. Beznosova and P. A. Hagelstein, \emph{Continuity of halo functions associated to homothecy invariant density bases}, Colloq. Math. \textbf{134} (2014), 235--243. \url{https://arxiv.org/abs/1212.4199}.
\bibitem{deguzman} M. de Guzm\'an, \emph{Differentiation of Integrals in $\mathbb R^n$}, Lecture Notes in Mathematics, vol. 481, Springer, 1975.
\bibitem{goel} D. Goel, \emph{De Guzm\'an's (1975) Halo Conjecture Is False}, preprint, December 2026. \url{https://hexagonmath.org/2612.01576v1}. Claimed disproof; its independent validation is not assumed here.
\bibitem{hagelstein} P. Hagelstein, \emph{Current perspectives on the Halo Conjecture}, Adv. Nonlinear Stud. \textbf{25} (2025), 489--501. \url{https://doi.org/10.1515/ans-2023-0157}.
\bibitem{hos} P. Hagelstein, G. Oniani and A. Stokolos, \emph{Sharp weak-type estimates for maximal operators associated to rare bases}, Bull. Lond. Math. Soc. (2023). \url{https://doi.org/10.1112/blms.12816}.
\bibitem{jmz} B. Jessen, J. Marcinkiewicz and A. Zygmund, \emph{Note on the differentiability of multiple integrals}, Fund. Math. \textbf{25} (1935), 217--234.
\bibitem{john} F. John, \emph{Extremum problems with inequalities as subsidiary conditions}, in Studies and Essays Presented to R. Courant on his 60th Birthday, Interscience, 1948, pp. 187--204.
\bibitem{companion} F. Sun, \emph{Beyond the Halo Conjecture: Structure and Extensions}, preprint, 2026. \url{https://arxiv.org/abs/2612.20778}.
\bibitem{counterexamples} F. Sun, \emph{Beyond the Halo Conjecture: Counterexamples in Perspective}, companion manuscript, December 16, 2026.
\end{thebibliography}
\end{document}